\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amssymb,mathtools,booktabs,array}
\usepackage[margin=2.7cm]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\A}{\mathbb A}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\title[Non-effective finite equivalence relations over a field]{Non-effective finite equivalence relations\\ on finite schemes over a field:\\ Venken's example checked, and a second one}
\author{Michel Hua}
\address{Independent researcher, Paris, France}
\email{michel@commutator.io}
\thanks{ORCID 0009-0002-8304-0683.}
\date{7 November 2026; revised 25 November, 13 and 20 December 2026}

\begin{document}
\begin{abstract}
In 1961 Grothendieck asked whether a closed equivalence relation on a finite scheme over a field, with finite but not necessarily flat projections, is always effective. In a lecture at Buffalo in 1973 he still called the question open. It had been answered in the negative in 1971 by Venken, in a two-page note about the descent of flat modules whose Corollary~3.1 is a non-effective equivalence relation on the spectrum of a local Artin algebra of dimension $33$ in six variables, over any field. We give a second example, in two variables, of length $15$ ($16$ in characteristic $2$), obtained by restricting Raicu's non-effective relation on the affine plane to a finite subscheme cut out by squares of invariant functions. It is proved by hand, in every characteristic at once: a general lemma reduces the comparison of the two ideals in degree $5$ to the subalgebra $C$ generated by three invariant functions, and a linear form on the degree-$5$ part of $A \otimes_C A$ separates the obstruction. The example is shorter than Venken's; it is not minimal, since a relation of length $12$ has been found since. We then recheck Venken's example by linear algebra, where the ideal of his relation exceeds, by one dimension in degree $4$, the ideal of $X \times_Y X$, $Y$ the quotient; this check is formalised in Lean, over any nonzero commutative ring, except for the dimension counts and for the criterion that turns this excess into non-effectivity. The computer checks of both examples, over $\Q$ and over the finite prime fields that the pivots require, are reported separately from the proofs.
\end{abstract}
\maketitle

\section{The question}

Let $k$ be a field, $X = \operatorname{Spec} A$ a finite $k$-scheme and $R \subset X \times_k X$ a closed subscheme whose points with values in every $k$-algebra form an equivalence relation. Its projections $R \rightrightarrows X$ are finite, but they need not be flat. The ring of invariants
\[
B = A^R = \{\, a \in A : a \otimes 1 - 1 \otimes a \in I_R \,\},
\]
with $I_R \subset A \otimes_k A$ the ideal of $R$, is a finite $k$-algebra, and $Y = \operatorname{Spec} B$ is the quotient of $X$ by $R$ in the category of schemes \cite[exp.~V]{sga3}. The relation is \emph{effective} when the morphism $R \to X \times_Y X$ is an isomorphism.

In the third of his talks on the construction of schemes, after the flat case, Grothendieck wrote that without flatness he did not know whether a finite equivalence relation is effective. He reduced the question to the spectrum of a local Artin ring with algebraically closed residue field, and said that it was open even over a field \cite[\S2, p.~212-05]{fga3}. The flat case is SGA~3, exp.~V \cite{sga3}.

The answer is in print. Venken's note of 1971 \cite{venken}, presented to the Académie on 5 April 1971, is titled after the descent of flat modules, and most of it is about modules: it constructs a finite injective morphism $f$ of local Artin rings which is a descent morphism for flat modules, and a descent datum on a free module which is not effective. On the way, its Corollary~3.1 states that a certain ideal of $B \otimes_A B$ is an equivalence ideal and that the equivalence relation it defines is not effective (his $B$ is our $A$, and his $A$ a subring of it). The ring is a local Artin algebra over an arbitrary field $K$, with residue field $K$, so this is a negative answer to the question over every field. Venken takes his definitions from Grothendieck's first talk on descent \cite{fga1}.

Two years later, at the end of a lecture of his algebraic geometry course at the State University of New York at Buffalo, on 11 July 1973, a listener asked for open problems and he gave this one: he said it was not known, that he expected the answer to be negative, and that it was very elementary \cite{buffalo}. In the appendix to Kollár's paper on quotients by finite equivalence relations, Raicu gave finite equivalence relations on $\A^2$ which are not effective \cite[\S50]{kollar}, and affine toric equivalence relations are effective \cite{raicu2010}. Philippe studied descent along unramified morphisms \cite{philippe}.

\begin{theorem}[Venken, 1971]\label{thm:venken}
Let $K$ be any field. There is a local Artin $K$-algebra of dimension $33$, with residue field $K$, and a closed equivalence relation on its spectrum, with finite projections, which is not effective.
\end{theorem}

\begin{theorem}\label{thm:main}
Let $k$ be any field. There is a graded local Artin $k$-algebra of dimension $15$ ($16$ if $k$ has characteristic $2$) with two generators, with residue field $k$, and a closed equivalence relation on its spectrum, with finite projections, which is not effective.
\end{theorem}

Both examples also answer the more general question, for $X$ finite over a noetherian base. The second is shorter than Venken's example as it is studied here: length $15$, or $16$ in characteristic~$2$, against $33$, and two generators against six. It is not minimal. A paper produced by AI and checked by no human, by its own statement \cite{alderliefste04453}, gives non-effective relations on two local algebras of length $12$ over every field. One of them lives on a subscheme of the plane scheme used in Section~\ref{sec:second}. The paper also announces that every closed equivalence relation on a local Artin $k$-algebra with residue field $k$ is effective when the length is at most $6$ or the cube of the maximal ideal is zero, so that the least length would lie between $7$ and $12$. We have not checked these statements. An example from the working version of that paper, on $k[m, n, x]/(m^2, mn, n^2, x^4)$, also of length $12$, is proved non-effective in Lean over every field (\href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Grothendieck/AlgebraicGeometry/EffectiveNagata12Question.lean}{\texttt{EffectiveNagata12Question.lean}}).

Section~\ref{sec:lin} recalls that effectivity is the equality of two ideals and proves a lemma that compares them in the first degree where the relation has an extra equation. Section~\ref{sec:second} gives the second example and proves Theorem~\ref{thm:main} by hand. Section~\ref{sec:venken} checks Venken's Corollary~3.1 by machine, since his note gives it in one line after a cohomological computation, and describes its formalisation in Lean. Section~\ref{sec:comp} reports the computations that found the second example and certify it over every field independently of the proof by hand, and Section~\ref{sec:scope} separates what is proved by hand, checked by scripts, formalised in Lean, and taken from the historical sources.

\section{Effectivity as linear algebra}\label{sec:lin}

With the notation of the question, $X \times_Y X = \operatorname{Spec}(A \otimes_B A)$ and $A \otimes_B A = (A \otimes_k A)/J_B$, where $J_B$ is the ideal generated by the $\delta(b) = b \otimes 1 - 1 \otimes b$, $b \in B$. By definition of $B$, $J_B \subseteq I_R$, and $R \to X \times_Y X$ is the closed immersion defined by $I_R / J_B$. So $R$ is effective if and only if $I_R = J_B$, a comparison of two subspaces of the finite-dimensional space $A \otimes_k A$. For any subalgebra $C \subseteq A$, the ideal $J_C$ generated by the $\delta(c)$, $c \in C$, is the kernel of $A \otimes_k A \to A \otimes_C A$; if $C \subseteq B$, then $J_C \subseteq J_B \subseteq I_R$. Since $\delta(uv) = (u \otimes 1)\,\delta(v) + \delta(u)\,(1 \otimes v)$, $J_C$ is generated by the $\delta(c)$ for $c$ in any set of generators of the algebra $C$.

Suppose now that $A = \bigoplus_{e \ge 0} A_e$ is graded with $A_0 = k$, that $A \otimes_k A$ carries the total grading, and that $I_R$ is homogeneous. Then $B$ is a graded subalgebra: if $a = \sum_e a_e$ is invariant, each $\delta(a_e)$ is the component of degree $e$ of $\delta(a) \in I_R$, so it lies in $I_R$. Hence $J_B$ is generated by the $\delta(b)$ with $b$ homogeneous of positive degree ($\delta$ vanishes on $A_0 = k$), and it is homogeneous; the comparison can be made degree by degree. A homogeneous invariant of degree $e$ contributes to $J_B$ only in degrees $\ge e$, so to compare the two ideals in degree $d$ it suffices to know the invariants of degree at most $d$. The following lemma says that in the first degree where $I_R$ has an equation not coming from a known subalgebra of invariants, the invariants of that degree are the only ones that matter.

\begin{lemma}\label{lem:general}
In this graded setting, let $C \subseteq B$ be a graded subalgebra and $d \ge 1$ an integer such that $(I_R)_e = (J_C)_e$ for every $e < d$; this holds, for instance, when $I_R$ is generated by $J_C$ and by homogeneous elements of degree at least $d$. Then:
\begin{enumerate}
\item $(J_B)_d = (J_C)_d + \delta(B_d)$: the invariants of degree less than $d$ give nothing in degree $d$ beyond $J_C$;
\item if $B_d = C_d$, in particular if $A_d = C_d$, then $(J_B)_d = (J_C)_d$, so that $R$ is not effective as soon as $(I_R)_d \ne (J_C)_d$, that is, as soon as some element of $(I_R)_d$ has a nonzero image in $(A \otimes_C A)_d$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $C \subseteq B$, $J_C \subseteq J_B$, and $\delta(B_d) \subseteq (J_B)_d$; so the right-hand side of (i) lies in the left-hand side. Conversely, $(J_B)_d$ is spanned by the products $\delta(b)\,t$ with $b \in B_e$, $1 \le e \le d$, and $t \in (A \otimes_k A)_{d-e}$. If $e < d$, then $\delta(b) \in (I_R)_e = (J_C)_e$, so $\delta(b)\,t \in J_C$. If $e = d$, then $t \in (A \otimes_k A)_0 = k$, and $\delta(b)\,t \in \delta(B_d)$. This proves (i). If $B_d = C_d$, then $\delta(B_d) = \delta(C_d) \subseteq (J_C)_d$; and $C_d \subseteq B_d \subseteq A_d$, so $A_d = C_d$ forces $B_d = C_d$. Then $(J_B)_d = (J_C)_d$, and if $(I_R)_d \ne (J_C)_d$, then $J_B \ne I_R$. Finally $(A \otimes_C A)_d = (A \otimes_k A)_d/(J_C)_d$. For the instance mentioned in the statement, the ideal generated by homogeneous elements of degree at least $d$ has no nonzero component in degrees $e < d$.
\end{proof}

The lemma does not use that $R$ is an equivalence relation, only that $I_R$ is a homogeneous ideal containing $J_C$, with $B$ defined as above. It reduces a proof of non-effectivity to two facts that do not involve $B$: an equality $A_d = C_d$, and a nonzero class in $(A \otimes_C A)_d$.

\section{The second example}\label{sec:second}

\subsection{Raicu's relation and its restriction}

Write $x = (x_1, x_2)$ and $y = (y_1, y_2)$ for the coordinates of $\A^2 \times \A^2$. Raicu's relation \cite[\S50]{kollar} is the closed subscheme $R \subset \A^2 \times \A^2$ with ideal
\[
I = \bigl(x_1^2 - y_1^2,\ x_1x_2 - x_2^2 - y_1y_2 + y_2^2,\ x_2^3 - y_2^3,\ (x_1y_2 - x_2y_1)\,y_2^3\bigr) \subset k[x_1, x_2, y_1, y_2].
\]
It is a finite equivalence relation on $\A^2$, defined over $\Z$, and it is not effective after base change to any field; the class of $(x_1y_2 - x_2y_1)\,y_2^3$ is the obstruction. These facts are Raicu's; the proof below uses only the first of them. Reflexivity, symmetry and transitivity of $I$ are rechecked by the script \texttt{check.py} of the directory \path{computations/effective/raicu} of the repository \cite{repo}, over $\Q$ or over $\F_p$ for a given prime $p$. The functions
\[
f_1 = x_1^2, \qquad f_2 = x_1x_2 - x_2^2, \qquad f_3 = x_2^3
\]
are invariant, since $f_i(x) - f_i(y)$ is one of the first three generators of $I$. Let
\[
Z = V(f_1^2, f_2^2, f_3^2) \subset \A^2, \qquad A = k[x_1, x_2]/(f_1^2, f_2^2, f_3^2).
\]
Since $f_1^2 = x_1^4$ and $f_3^2 = x_2^6$, $Z$ is supported at the origin, and $A$ is a local Artin algebra with residue field $k$; a count in each degree shows that the Hilbert function of $A$ is $1, 2, 3, 4, 3, 2$ (in degree~$6$ the three relations coming from $f_2^2$ have a $3 \times 3$ matrix of determinant~$-4$, invertible when $2 \ne 0$), so that $\dim_k A = 15$. In characteristic~$2$, $f_2^2 = x_1^2x_2^2 + x_2^4$ loses its middle term, the Hilbert function is $1, 2, 3, 4, 3, 2, 1$ and $\dim_k A = 16$; the proof below uses only degrees at most~$5$, where nothing changes. Let $R_Z = R \cap (Z \times Z)$, the closed subscheme of $Z \times Z$ with ideal $I_{R_Z}$, the image of $I$ in $A \otimes_k A$.

\begin{lemma}\label{lem:restriction}
$R_Z$ is a closed equivalence relation on $Z$ with finite projections.
\end{lemma}

\begin{proof}
For every $k$-algebra $T$, $R_Z(T) = R(T) \cap (Z(T) \times Z(T))$ is the restriction of an equivalence relation on $\A^2(T)$ to the subset $Z(T)$, hence an equivalence relation. $R_Z$ is closed in $Z \times Z$, which is finite over $Z$ by either projection.
\end{proof}

The restriction to $Z$ is what lets a question about $\A^2$ be asked about a finite scheme. It is not formal that non-effectivity survives it: the ring of invariants of $R_Z$ is computed on $A$, not on $k[x_1, x_2]$, and it can be larger than the image of the invariants on $\A^2$, so that $J_B$ can grow. We now prove that it does not grow enough.

All the ideals above are homogeneous for the standard grading. In $k[x, y] = k[x_1, x_2, y_1, y_2]$ put $K = (f_1^2, f_2^2, f_3^2)(x) + (f_1^2, f_2^2, f_3^2)(y)$, so that $A \otimes_k A = k[x, y]/K$. The ideal of $R_Z$ lifts to $I + K$, and $J_B$ lifts to $J + K$, where $J$ is generated by the $b(x) - b(y)$ for $b$ running over homogeneous lifts of a basis of $B$. Let $C \subset A$ be the subalgebra generated by the classes of $f_1, f_2, f_3$; it lies in $B$. Put $g_i = f_i(x) - f_i(y)$, the first three generators of $I$, and
\[
L = (g_1, g_2, g_3) + K \subset k[x, y],
\]
the preimage of $J_C$ (Section~\ref{sec:lin}), so that $k[x, y]/L = A \otimes_C A$ and $L \subseteq J + K \subseteq I + K$. The witness is the last generator of $I$,
\[
w = (x_1y_2 - x_2y_1)\,y_2^3,
\]
Raicu's obstruction, of degree $5$.

\subsection{Some degrees of $A$}
In degrees at most $3$, $A$ coincides with $k[x_1, x_2]$. In degree $4$ the relations are $x_1^4 = 0$ and $f_2^2 = x_1^2x_2^2 - 2x_1x_2^3 + x_2^4 = 0$, so $A_4$ has dimension $3$, with basis $x_1^3x_2$, $x_1^2x_2^2$, $x_1x_2^3$, and
\begin{equation}\label{eq:A4}
x_2^4 = 2x_1x_2^3 - x_1^2x_2^2.
\end{equation}
In degree $5$, $x_1^5 = x_1^4x_2 = 0$, and $x_1 f_2^2 = x_2 f_2^2 = 0$ give $x_1x_2^4 = 2x_1^2x_2^3 - x_1^3x_2^2$ and $x_2^5 = 3x_1^2x_2^3 - 2x_1^3x_2^2$. So $A_5$ is spanned by $x_1^3x_2^2$ and $x_1^2x_2^3$, and since $f_1f_3 = x_1^2x_2^3$ and $f_2f_3 = x_1x_2^4 - x_2^5 = x_1^3x_2^2 - x_1^2x_2^3$,
\begin{equation}\label{eq:C5}
C_5 = A_5.
\end{equation}
These formulas have integer coefficients and hold in every characteristic. The graded pieces of $C$ in low degree are $C_1 = 0$, $C_2 = kf_1 + kf_2$, $C_3 = kf_3$, $C_4 = kf_1f_2$ (because $f_1^2 = f_2^2 = 0$ in $A$) and $C_5 = A_5$.

\subsection{Reduction to $A \otimes_C A$}

\begin{lemma}\label{lem:reduction}
$(J + K)_5 = L_5$, and $(I + K)_5 = L_5 + kw$.
\end{lemma}

\begin{proof}
In $A \otimes_k A$, $J_C$ is generated by the images of $g_1, g_2, g_3$, since $f_1, f_2, f_3$ generate $C$ (Section~\ref{sec:lin}), and $I_{R_Z}$ is generated by $J_C$ and the image of $w$, which has degree $5$. Lemma~\ref{lem:general} applies with $d = 5$: $(I_{R_Z})_e = (J_C)_e$ for $e < 5$, and $A_5 = C_5$ by \eqref{eq:C5}, so $(J_B)_5 = (J_C)_5$. Taking preimages in $k[x, y]$, all of which contain $K$, gives $(J + K)_5 = L_5$. The second equality holds because $I + K = L + (w)$ and the degree-$5$ part of the ideal $(w)$ is $kw$.
\end{proof}

So $R_Z$ is not effective as soon as $w \notin L_5$, that is, as soon as the class of $w$ in $(A \otimes_C A)_5$ is not zero. The ring $B$ plays no further role.

\subsection{A presentation of $A \otimes_C A$}
Let $C_+ = \bigoplus_{e > 0} C_e$ be the augmentation ideal of $C$. In $A/C_+A = k[x_1, x_2]/(f_1, f_2, f_3)$ one has $x_1^2 = 0$ and $x_1x_2 = x_2^2$, hence $x_1^2x_2 = 0$ and $x_1x_2^2 = x_2^3 = 0$; this ring has basis $1, x_1, x_2, x_2^2$. By the graded Nakayama lemma,
\[
e_0 = 1, \quad e_1 = x_1, \quad e_2 = x_2, \quad e_3 = x_2^2
\]
generate $A$ as a $C$-module. For a graded module $M$ and an integer $j$, write $M(-j)$ for $M$ with degrees shifted, $M(-j)_d = M_{d-j}$. Let
\[
F = C \oplus C(-1) \oplus C(-1) \oplus C(-2)
\]
be the graded free $C$-module on four basis elements of degrees $0, 1, 1, 2$, mapped to $e_0, e_1, e_2, e_3$, and $E \subset F$ the graded module of relations: the $(c_0, c_1, c_2, c_3)$ with $\sum c_j e_j = 0$ in $A$, an element of $E_d$ having $c_0 \in C_d$, $c_1, c_2 \in C_{d-1}$ and $c_3 \in C_{d-2}$. Tensoring the exact sequence $0 \to E \to F \to A \to 0$ with $A$ over $C$ gives, by right exactness,
\[
A \otimes_C A = (A \otimes_C F)/AE, \qquad A \otimes_C F = A \oplus A(-1) \oplus A(-1) \oplus A(-2),
\]
where $(a_0, a_1, a_2, a_3)$ stands for $\sum a_j \otimes e_j$ and $AE$ is the $A$-submodule generated by the image of $E$. In degree $5$, $(A \otimes_C F)_5 = A_5 \oplus A_4 \oplus A_4 \oplus A_3$, and $(AE)_5$ is spanned by the products $a r$ with $r \in E_d$, $d \le 5$, and $a \in A_{5-d}$. The class of $w = x_1 \otimes x_2^4 - x_2 \otimes x_1x_2^3 = x_1 \otimes f_3 e_2 - x_2 \otimes f_3 e_1$ is
\[
W = (0,\ -x_2^4,\ x_1x_2^3,\ 0).
\]

\subsection{The relations up to degree $5$}
\begin{itemize}
\item $E_d = 0$ for $d \le 2$: in degree $2$ a relation reads $c_0 + \gamma x_2^2 = 0$ with $c_0 \in kf_1 + kf_2$ and $\gamma \in k$, and $x_1^2$, $x_1x_2 - x_2^2$, $x_2^2$ are independent; degrees $0$ and $1$ are clear.
\item $E_3 = k\rho$ with $\rho = (f_3,\ f_2,\ f_2 - f_1,\ 0)$. The identity $f_3 + x_1f_2 + x_2(f_2 - f_1) = 0$ holds in $k[x_1, x_2]$. The five products $f_3$, $x_1f_1$, $x_2f_1$, $x_1f_2$, $x_2f_2$ span $A_3$ (they give $x_2^3$, $x_1^3$, $x_1^2x_2$, then $x_1x_2^2$), which has dimension $4$, so the relations of degree $3$ form a line.
\item $E_4 = k\sigma_1 + k\sigma_2$ with
\[
\sigma_1 = (0,\ -f_3,\ f_3,\ f_2), \qquad \sigma_2 = (0,\ -2f_3,\ f_3,\ f_1).
\]
Indeed $-x_1f_3 + x_2f_3 + x_2^2f_2 = 0$ in $k[x_1, x_2]$, and $-2x_1f_3 + x_2f_3 + x_2^2f_1 = f_2^2$, which is $0$ in $A$. The space $F_4 = C_4 \oplus C_3 \oplus C_3 \oplus C_2$ has dimension at most $5$, and its image contains $x_1f_3 = x_1x_2^3$, $x_2^2f_1 = x_1^2x_2^2$ and $f_1f_2 + x_2^2f_1 = x_1^3x_2$, which span $A_4$. So $E_4$ has dimension at most $2$, and $\sigma_1, \sigma_2$ are independent (look at the last entries).
\item An element of $E_5$ has $c_1 \in C_4 = kf_1f_2$ and $c_3 \in C_3 = kf_3$. Nothing more is needed.
\end{itemize}

\subsection{The linear form}
Let $\lambda$ be the linear form on the forms of degree $4$ with $\lambda(x_1^ix_2^{4-i}) = 1$ for $0 \le i \le 3$ and $\lambda(x_1^4) = 0$. Since $\lambda(f_2^2) = 1 - 2 + 1 = 0$, it is defined on $A_4$. Let $\nu$ be the linear form on $A_3$ with
\[
\nu(x_1^3) = \nu(x_1^2x_2) = 2, \qquad \nu(x_1x_2^2) = 1, \qquad \nu(x_2^3) = 0,
\]
and put $\varphi(a_0, a_1, a_2, a_3) = \lambda(a_1) + \nu(a_3)$ on $(A \otimes_C F)_5$.

\begin{lemma}\label{lem:form}
$\varphi$ vanishes on $(AE)_5$, and $\varphi(W) = -1$.
\end{lemma}

\begin{proof}
By the list above it suffices to evaluate $\varphi$ on $a\rho$ for $a \in A_2$, on $b\sigma_1$ and $b\sigma_2$ for $b \in A_1$, and on $E_5$.
\begin{itemize}
\item $\varphi(a\rho) = \lambda(af_2)$, and for $a = x_1^2, x_1x_2, x_2^2$, $af_2$ is $x_1^3x_2 - x_1^2x_2^2$, $x_1^2x_2^2 - x_1x_2^3$, $x_1x_2^3 - x_2^4$: each has $\lambda = 1 - 1 = 0$.
\item $\varphi(b\sigma_1) = -\lambda(bf_3) + \nu(bf_2)$. For $b = x_1$: $-\lambda(x_1x_2^3) + \nu(x_1^2x_2) - \nu(x_1x_2^2) = -1 + 2 - 1 = 0$. For $b = x_2$: $-\lambda(x_2^4) + \nu(x_1x_2^2) - \nu(x_2^3) = -1 + 1 - 0 = 0$.
\item $\varphi(b\sigma_2) = -2\lambda(bf_3) + \nu(bf_1)$. For $b = x_1$: $-2 + \nu(x_1^3) = 0$. For $b = x_2$: $-2 + \nu(x_1^2x_2) = 0$.
\item For $r \in E_5$, $\varphi(r) = \lambda(c_1) + \nu(c_3)$ is a combination of $\lambda(f_1f_2) = \lambda(x_1^3x_2) - \lambda(x_1^2x_2^2) = 0$ and $\nu(f_3) = \nu(x_2^3) = 0$.
\end{itemize}
Finally $\varphi(W) = -\lambda(x_2^4) = -1$.
\end{proof}

\begin{proposition}\label{prop:hand}
Over every field, $w \in (I + K)_5$ and $w \notin (J + K)_5$. Hence $R_Z$ is not effective.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:form}, $\varphi$ induces a linear form on $(A \otimes_C A)_5 = (A \otimes_C F)_5/(AE)_5$ that does not vanish on the class of $w$, so $w \notin L_5$. By Lemma~\ref{lem:reduction}, $(J + K)_5 = L_5$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
$A$ is a graded local Artin $k$-algebra with two generators, residue field $k$ and dimension $15$ ($16$ in characteristic $2$); $R_Z$ is a closed equivalence relation on $Z = \operatorname{Spec} A$ with finite projections by Lemma~\ref{lem:restriction}, and it is not effective by Proposition~\ref{prop:hand}.
\end{proof}

All the numbers in the proof are integers, and the only one that has to be nonzero is $\varphi(W) = -1$; so the argument is the same in every characteristic, $2$ and $3$ included, although $A$ has length $16$ in characteristic $2$. The proof does not determine $B$: through Lemma~\ref{lem:general}, it only uses that invariants of degree at most $4$ give differences in $L$, and that $A_5 = C_5$. It does not transport Raicu's argument on $\A^2$ either; it compares $R_Z$ with $Z \times_{\operatorname{Spec} C} Z$ directly. The script \texttt{hand.py} of the directory \path{computations/effective/raicu} of the repository \cite{repo} checks each identity used above over $\Z$.

\section{Venken's example}\label{sec:venken}

Let $K$ be a field. In Venken's notation \cite{venken}, $\mathbf B = K[M, N, X, Y, Z, W]/\mathbf I$, where $\mathbf I$ is generated by
\[
M^2,\ MN,\ N^2,\ X^3,\ Y^3,\ Z^3,\ W^3,\ YZ,\ NY,\ MZ,\ NXY,\ MYW
\]
and all monomials of degree $3$ in $X, Y, Z, W$; lower-case letters denote the classes. Let $\mathbf A \subset \mathbf B$ be the subalgebra generated by $m$, $n$, $mx$, $nw$ and $my - nz$. Its maximal ideal has square zero, so $\dim_K \mathbf A = 6$. Venken proves that $\mathbf A \to \mathbf B$ is a descent morphism for flat modules, that $H^1(\mathbf B/\mathbf A, \mathbb G_a) \ne 0$, with $mxy \otimes w$ giving a nonzero class, and deduces:

\begin{quote}
\emph{Corollary 3.1.} The ideal $\mathbf J$ of $\mathbf B \otimes_{\mathbf A} \mathbf B$ generated by $mxy \otimes w$ is an equivalence ideal, and the equivalence relation it defines is not effective.
\end{quote}

As a closed subscheme of $\operatorname{Spec}(\mathbf B \otimes_K \mathbf B)$, this relation $R_V$ has ideal
\[
I_V = \bigl(a \otimes 1 - 1 \otimes a : a = m, n, mx, nw, my - nz\bigr) + (mxy \otimes w),
\]
since the first generators cut $\mathbf B \otimes_{\mathbf A} \mathbf B$ out of $\mathbf B \otimes_K \mathbf B$. Its points are an equivalence relation on $\operatorname{Spec} \mathbf B$ over $K$, and its projections are finite because $\mathbf B$ is. All the generators are monomials or binomials of one degree, so the graded setting of Section~\ref{sec:lin} applies with every variable of degree $1$.

\begin{proposition}\label{prop:venken}
Over every field $K$:
\begin{enumerate}
\item $\dim \mathbf B = 33$, and $\mathbf B$ vanishes in degrees above $3$;
\item $I_V$ satisfies the three axioms of an equivalence relation: it lies in the kernel of the multiplication, it is stable under the exchange of factors, and its image under $p_{13}$ lies in the ideal generated by its images under $p_{12}$ and $p_{23}$ in $\mathbf B^{\otimes 3}$;
\item the ring of invariants $\mathbf B^{R_V}$ has dimension $10$, so it is strictly larger than $\mathbf A$;
\item $I_V$ and $J_{\mathbf B^{R_V}}$ differ only in degree $4$, where their dimensions are $269$ and $268$, and $mxy \otimes w$ does not lie in $J_{\mathbf B^{R_V}}$.
\end{enumerate}
\end{proposition}

So $R_V$ is not effective in the sense of Section~\ref{sec:lin}, as Venken states. Venken notes that the ideal generated by $M^2$, $MN$, $N^2$ and the monomials of degree $3$ in $X, Y, Z, W$ would suffice, the other generators only simplifying his computations. The same check on that ideal gives $\dim \mathbf B = 45$, invariants of dimension $8$, and again a gap of one dimension in degree $4$ ($410 > 409$).

The proposition is checked by computer. The script \texttt{venken.py} of the directory \path{computations/effective/venken} of the repository \cite{repo} works in the monomial basis of $\mathbf B^{\otimes 2}$ and $\mathbf B^{\otimes 3}$ and performs the comparisons by Gaussian elimination over $\Q$. Every pivot it meets is $\pm 1$, so every operation of the elimination has integer coefficients, and the same operations, reduced modulo any prime $p$, form an elimination over $\F_p$ with the same pivot positions. The ranks are therefore the same over $\Q$ and over every $\F_p$, and the integer bases of the kernels produced over $\Q$ reduce modulo $p$ to bases of the kernels over $\F_p$; since ranks do not change under extension of scalars, the dimensions hold over every field. The script was also run directly over $\F_p$ for $p = 2, 3, 5, 7, 11, 101$, with the same result.

Most of the proposition is also formalised in Lean~4 with Mathlib, over every nontrivial commutative ring, from integer certificates checked by the Lean kernel, in the repository \cite{leanrepo}. Two files and three theorems are concerned:
\begin{itemize}\raggedright
\item \path{Grothendieck/AlgebraicGeometry/EffectiveVenken.lean}, theorem \path{Grothendieck.EffectiveVenken.venken_not_effective}: (ii), the equality of $\mathbf B^{R_V}$ with the span of $1, m, n, mx, nz - my, nw, mx^2, my^2, nz^2, nw^2$, and $mxy \otimes w \in I_V$, $mxy \otimes w \notin J_{\mathbf B^{R_V}}$, the last by an integer linear form on $(\mathbf B \otimes \mathbf B)_4$ that vanishes on $J_{\mathbf B^{R_V}}$ and takes the value $1$ at $mxy \otimes w$;
\item \path{Grothendieck/AlgebraicGeometry/EffectiveVenkenRelation.lean}, theorems \path{venken_isEquivalenceRelation} and \path{venken_existsUnique_groupoidScheme} of the namespace \path{Grothendieck.EffectiveVenken.Relation}: $R_V$ is an equivalence relation of schemes over $\operatorname{Spec} K$ and extends uniquely to a groupoid scheme, with the vocabulary of AxiomMath's Lean formalisation of the Stacks Project, tags 022P and 0233.
\end{itemize}
The dimensions $33$, $10$, $269$ and $268$ are not stated in Lean, and the identification of $J_{\mathbf B^{R_V}} \ne I_V$ with non-effectivity in the language of schemes, the criterion of Section~\ref{sec:lin}, is not formalised.

\section{Computations}\label{sec:comp}

The second example was found by computer before it was proved by hand, and the computation also certifies it over every field independently of Section~\ref{sec:second}. We report it here with the notation of that section.

\begin{proposition}\label{prop:dims}
Over $\Q$ and over $\F_p$ for every prime $p$:
\begin{enumerate}
\item for $d = 1, \dots, 7$, the forms $a \in k[x_1, x_2]_d$ with $a(x) - a(y) \in I + K$ make up a space of dimension $0, 2, 1, 3, 6, 7, 8$ respectively, $27$ in all;
\item in the degrees $d \le 14$ the ideals $I + K$ and $J + K$ differ only in degree $5$, where
\[
\dim_k (I + K)_5 = 52 > 51 = \dim_k (J + K)_5,
\]
and $w \in (I + K)_5$, $w \notin (J + K)_5$.
\end{enumerate}
\end{proposition}

The first version of this note stated (i) as \emph{$27$ independent differences $b(x) - b(y)$ modulo $I + K$}, which was wrong: such a difference lies in $I + K$ by definition of an invariant. The number $27$ counts the independent forms $a$ found by the script, that is, the homogeneous lifts of invariants of positive degree at most $7$, the forms of $(f_1^2, f_2^2, f_3^2)$, which lift $0$, included. As $a \mapsto a(x) - a(y)$ is injective on forms of positive degree, it is also the dimension of the span of these differences in $k[x, y]$, before the quotient by $K$. The forms of $(f_1^2, f_2^2, f_3^2)$ of degree $d = 1, \dots, 7$ have dimension $0, 0, 0, 2, 4, 7, 8$ ($0, 0, 0, 2, 4, 6, 8$ in characteristic~$2$), by the Hilbert function of Section~\ref{sec:second}. So $\dim B_d = 0, 2, 1, 1, 2, 0, 0$ for $d = 1, \dots, 7$ ($0, 2, 1, 1, 2, 1, 0$ in characteristic~$2$). Comparing with the graded pieces of $C$ (Section~\ref{sec:second}; $C_6 = 0$, every product of degree $6$ of the $f_i$ containing a square): $B = C$, of dimension $7$, outside characteristic~$2$, while in characteristic~$2$, $B = C \oplus A_6$ has dimension $8$. As $A$ vanishes in degrees above $6$, these are all the invariants. The proof of Section~\ref{sec:second} does not depend on any of these counts: it uses neither $B$ nor the number $27$, only $C \subseteq B$ and $A_5 = C_5$; and Lemma~\ref{lem:reduction} accounts for the dimensions in (ii), $52 = 51 + 1$.

The proposition is a finite computation: the degree-$d$ parts are spanned by monomial multiples of the generators, the forms of (i) are the kernel of a linear map on the forms of degree $d$ in $x$, and the dimensions are ranks. The script \texttt{scan.py} of the directory \path{computations/effective/raicu} of the repository \cite{repo}, run with \texttt{EXP=2,2,2}, performs it by Gaussian elimination over $\Q$ or over $\F_p$, and prints the dimensions of (i) degree by degree, those of (ii), and the two membership tests for $w$.

\begin{proof}[Proof that it holds over every field]
A field $k$ contains $\Q$ or some $\F_p$, and all the data are defined over the prime field: ranks of matrices with entries in the prime field do not change under extension of scalars. It remains to cover every prime field.

Over $\Q$ the elimination divides only by pivots. Each coefficient it produces is an integer combination of the input coefficients, all integers, divided by a product of pivots. If a prime $p$ divides neither the numerator nor the denominator of any pivot, all these coefficients are $p$-integral, and their reductions modulo $p$ form an elimination over $\F_p$ with the same pivot positions. It gives the same ranks, and its kernel bases are the reductions modulo $p$ of the kernel bases found over $\Q$; this is the sense in which the kernels are the same, the spaces themselves living over different fields. The script \texttt{certify\_scan.py} reruns the computation over $\Q$ and records the prime factors of all pivots; they are $2, 3, 5, 7, 13, 41$ and $61$. For every other prime the proposition over $\F_p$ follows from the one over $\Q$. For these seven primes \texttt{scan.py} was run directly over $\F_p$, with the same result.
\end{proof}

\begin{remark}
Why this $Z$. Among the subschemes $V(f_1^a, f_2^b, f_3^c)$ with $a, b, c \le 3$, sixteen were tried over $\F_3$, and the smallest on which the obstruction survives is $a = b = c = 2$; with exponents $(3, 3, 2)$ one gets length $27$, with gaps in degrees $5$ and $6$. This is a search among these sixteen subschemes only, and it does not show that $Z$ is minimal among all examples. Other ideals give shorter examples, of length $12$ (see the end of Section~1). A random search over $48$ small monomial algebras over $\F_2$ and $\F_3$ found no non-effective relation; Raicu's theorem that affine toric equivalence relations are effective \cite{raicu2010} suggests why.
\end{remark}

\begin{remark}
Grothendieck reduced the question to an algebraically closed residue field; both examples have residue field $k$, which may be chosen algebraically closed. Both are also graded, which the question does not require.
\end{remark}

\subsection*{Reproducibility}
The scripts are those of the repository \cite{repo} at commit \texttt{0c1e5880}, in the directory \path{computations/effective}; they use Python~3 and its standard library only, and the argument \texttt{P} is $0$ for $\Q$ or a prime $p$ for $\F_p$. From \path{computations/effective/raicu}:
\begin{itemize}\raggedright
\item \texttt{python3 hand.py}: the identities of Section~\ref{sec:second}, over $\Z$;
\item \texttt{python3 check.py P}: reflexivity, symmetry and transitivity of Raicu's relation, over $\Q$ or $\F_p$;
\item \texttt{EXP=2,2,2 python3 scan.py P}: Proposition~\ref{prop:dims}, over $\Q$ or $\F_p$;
\item \texttt{EXP=2,2,2 python3 certify\_scan.py}: the primes dividing a pivot over $\Q$;
\item \texttt{EXP=a,b,c python3 scan.py 3}: the search among the $V(f_1^a, f_2^b, f_3^c)$ of the first remark.
\end{itemize}
{\raggedright From \path{computations/effective}, \texttt{python3 search.py 2 400 3 all 6} runs the random search of the same remark over $\F_2$. From \path{computations/effective/venken}: \texttt{python3 venken.py P} for Proposition~\ref{prop:venken} (with \texttt{P} $= 0$ it also prints the primes dividing a pivot), \texttt{python3 venken.py P simple} for the ideal of Venken's footnote, and \texttt{python3 lean\_cert.py DIR}, which writes the Lean certificates to the directory \texttt{DIR}. The Lean files are those of the repository \cite{leanrepo} at commit \texttt{e52bf16} (Lean v4.35.0, Mathlib pinned in \texttt{lakefile.toml}). From a clone, with \texttt{elan} installed:\par}
\begin{itemize}
\item \texttt{lake exe cache get};
\item \texttt{lake build Grothendieck.AlgebraicGeometry.EffectiveVenken}\\ \texttt{\phantom{lake build }Grothendieck.AlgebraicGeometry.EffectiveVenkenRelation}.
\end{itemize}
The build fails on any warning, hence on any \texttt{sorry}; the build of that commit passed in the repository's continuous integration.

\section{What is proved, checked and formalised}\label{sec:scope}

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.3cm}>{\raggedright\arraybackslash}p{11.1cm}@{}}
\toprule
Status & Results \\
\midrule
Proved by hand & The criterion $I_R = J_B$ and Lemma~\ref{lem:general} (Section~\ref{sec:lin}); Lemma~\ref{lem:restriction}, Lemmas~\ref{lem:reduction} and~\ref{lem:form}, Proposition~\ref{prop:hand}, hence Theorem~\ref{thm:main} (Section~\ref{sec:second}). Not checked by a specialist; not formalised. \\
Checked by scripts & Every identity of Section~\ref{sec:second} (\texttt{hand.py}, over $\Z$); Proposition~\ref{prop:venken} (\texttt{venken.py}); Proposition~\ref{prop:dims} and the counts that follow it (\texttt{scan.py}, \texttt{certify\_scan.py}); the searches of the first remark of Section~\ref{sec:comp}. \\
Formalised in Lean & Proposition~\ref{prop:venken}\,(ii), the ten invariants spanning $\mathbf B^{R_V}$, $mxy \otimes w \in I_V \setminus J_{\mathbf B^{R_V}}$, over every nontrivial commutative ring; $R_V$ as an equivalence relation of schemes and a groupoid scheme. Not formalised: the dimensions $33$, $10$, $269$ and $268$; the criterion of Section~\ref{sec:lin}; Venken's statements on flat descent; the second example. \\
Historical claims & Grothendieck's question and reduction: \cite[\S2, p.~212-05]{fga3}. Venken's Corollary~3.1, its setting and dates: his note \cite{venken}; the repository records a reading on Gallica on 7 November 2026 (\path{computations/effective/README.md}). The Buffalo problem: a transcript of the passage made from the automatic captions of the recording \cite{buffalo}, not checked against the audio by a person. Raicu's relation and its non-effectivity on $\A^2$: \cite[\S50]{kollar}; the toric result: \cite{raicu2010}. Philippe's paper is cited by its title only and is not used. \\
\bottomrule
\end{tabular}
\end{center}

\subsection*{Use of language models}
The question was located in the recording of the Buffalo lecture and in \cite{fga3} with language models (Claude Opus~5.5, Anthropic), which also found Raicu's example, proposed the restriction to $Z$, wrote the scripts and a first draft of this text, under the author's direction. Venken's note was read on Gallica, and its Corollary~3.1 found to answer the question, after the first version of this text had claimed the case of a finite scheme over a field to be new. The proof by hand of Section~\ref{sec:second} was found the same way, the scripts serving to search for the linear form $\varphi$; each of its steps is a short computation that a reader can redo with pencil and paper. No specialist has checked it. This revision answers a reading report produced with another language model (Perplexity): it corrects the statement of Proposition~\ref{prop:dims}, whose count was misdescribed in the first version, extracts Lemma~\ref{lem:general} from the proof by hand, and was itself written with Claude Opus~5.5. Propositions~\ref{prop:venken} and~\ref{prop:dims} rest on the scripts, which anyone can rerun. The author has checked the criterion of Section~\ref{sec:lin} and Venken's example (Section~\ref{sec:venken}); Lemma~\ref{lem:general} is new in this revision.

\end{document}